\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Cazenave's Randi\'{c} index conjecture and the sharp\\ second-eigenvalue coefficient}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let \(G\) be a finite simple connected graph, \(R(G)\) its Randi\'{c} index, and \(\lambda_2(G)\) its second-largest adjacency eigenvalue. We prove the first inequality in Cazenave's Table 1, \(R(G)^2\ge |V(G)|-1+\lambda_2(G)\), with equality only for stars on at least three vertices. We determine the largest valid coefficient of \(\lambda_2(G)\) to be \((\sqrt2-3/4)/((\sqrt5-1)/2)\). The sharp inequality attains equality exactly on the same stars and on the four-vertex path.
The new range needed to settle the original inequality is \(0<\lambda_2(G)<1\); outside this interval the coefficient-one bound follows from known inequalities.
\end{abstract}

\section{Statements}
Write \(n=|V(G)|\ge2\), \(m=|E(G)|\), and \(R=\sum_{uv\in E(G)}(d_ud_v)^{-1/2}\), where \(d_v\) is the degree of \(v\). Let \(\lambda_1\ge\lambda_2\ge\dotsb\ge\lambda_n\) be the adjacency eigenvalues, in algebraic order with multiplicity, and set \(t=\lambda_2\). The ordinary Laplacian of a connected graph has rank \(n-1\); hence the first assertion is exactly row 1 of Table 1 in \cite{cazenave}.

For \(t\ge1\), the coefficient-one inequality is a consequence of the negative square-energy bound of Liu--Tang--Zhang \cite[Theorem 1.2]{ltz} and the Favaron--Mah\'eo--Sacl\'e inequality \cite{fms}, as explained in Section~\ref{sec:energy}. For \(t\le0\), it follows from the classical star bound of Bollob\'as--Erd\H{o}s \cite{be}. The contribution here is to close the remaining interval \(0<t<1\) and obtain the sharp coefficient and the equality cases for the full class.
\begin{theorem}\label{th:row}
For every finite simple connected graph on \(n\ge2\) vertices,
\[
R^2\ge n-1+\lambda_2.
\]
Equality holds exactly for the stars \(K_{1,n-1}\) with \(n\ge3\).
\end{theorem}
\begin{theorem}\label{th:sharp}
In the same class of graphs,
\[
R^2\ge n-1+c_*\lambda_2,\qquad
c_*=\frac{\sqrt2-3/4}{(\sqrt5-1)/2}=1.0747201197\ldots.
\]
The coefficient \(c_*\) is best possible, and equality holds exactly on \(P_4\) and the stars \(K_{1,n-1}\) with \(n\ge3\).
\end{theorem}

\section{Square-energy bridge}\label{sec:energy}

Put $L=\lambda_1(G)>0$ and let $m$ be the number of edges. The Favaron--Mah\'{e}o--Sacl\'{e} inequality \cite{fms} $m\le LR$ (1993; see \cite[Theorem 2]{cazenave}) gives an exact nonnegative remainder:

\[
R^2\ge \frac{m^2}{L^2}=2m-L^2+\frac{(m-L^2)^2}{L^2}.
\]

By the trace identity and Liu--Tang--Zhang \cite[Theorem 1.2]{ltz}, the negative square-energy sum is at least $n-1$. Consequently

\[
R^2\ge n-1+\sum_{i\ge2,\ \lambda_i>0}\lambda_i^2+\frac{(m-L^2)^2}{L^2}.
\]

This supplies the conjectured lower bound when $t\ge1$, and is strict when $t>1$. If $t\le0$, the classical Bollob\'{a}s--Erd\H{o}s bound \cite{be} $R\ge\sqrt{n-1}$, with equality only on the star, is enough. At $t=0$ the stars $K_{1,n-1}$, $n\ge3$, give equality, while $t<0$ is strict. The sole interval left is $0<t<1$. This argument differs from Cazenave's reported proof of \#643 (Conjecture S) \cite{cazenave}: that proof uses the same 2026 square-energy input but derives $R>t+1$, which by itself does not give the present inequality.

\section{Leaf deletion keeps the excess over the star}

The local estimate \(R(G)-R(G-w)\ge\sqrt d-\sqrt{d-1}\) already appears in Ili\'{c}'s proof of Lemma~3.1(d) \cite{ilic}, in work on the radius. We recall it and normalize by the star value at each order to use it for the remaining spectral range.

Suppose $w$ is a leaf and $v$ its neighbor of degree $d$ in $G$, with $N=|G|\ge3$. All nontrivial changes in $R$ occur at $v$. Exactly,

\[
R(G)-R(G-w)=\frac1{\sqrt d}
-\left(\frac1{\sqrt{d-1}}-\frac1{\sqrt d}\right)
\sum_{u\in N(v)\setminus\{w\}}\frac1{\sqrt{d_u}} .
\]

The sum is at most $d-1$, whence the increment is at least $\sqrt d-\sqrt{d-1}\ge\sqrt{N-1}-\sqrt{N-2}$. Thus the excess $R-\sqrt{N-1}$ cannot increase on deleting leaves. This exact comparison, rather than a bound on the uncentered $R$ alone, permits a uniform reduction to the 2-core.

\section{Cyclic graphs with second eigenvalue between zero and one}\label{sec:cyclic}

We first prove $R>\sqrt n$ for every connected graph containing a cycle and $n\ge6$. Let $C$ be its 2-core, of order $k\ge3$. If $k\ge4$, Delorme--Favaron--Rautenbach \cite[Theorem 1]{dfr} gives for any graph of order $k$ of minimum degree at least 2

\[
R(C)\ge \frac{2k-4}{\sqrt{2k-2}}+\frac1{k-1}.
\]

 Subtracting $\sqrt{k-1}$ gives $f(k-1)$, where $f(x)=(\sqrt2-1)\sqrt{x}-\sqrt{2/x}+1/x$, increasing for $x\ge3$, as the derivative is positive. Then $R(G)-\sqrt{n-1}\ge f(3)> \sqrt6-\sqrt5\ge\sqrt n-\sqrt{n-1}$. For example $f(3)=\sqrt6+1/3-\sqrt{2/3}-\sqrt3>0.232$ by rational bounds, while $\sqrt6-\sqrt5<5/23$. If $k=3$, the graph is unicyclic. Gao--Lu \cite[Theorem 4]{gaolu} gives its minimum at the star plus one extra edge between leaves, $S_n^*$. There $R=\sqrt{n-1}+1/2-(2-\sqrt2)/\sqrt{n-1}>\sqrt n$ for $n\ge6$: the difference from $\sqrt n$ increases with $n$, and at 6 it is greater than $1/2-3/11-5/23>0$. These bounds are stronger than needed in the interval.

For completeness, small cyclic graphs:\begin{itemize}
\item At $n=5$, a full 2-core gives $R\ge6/\sqrt8+1/4>\sqrt5$. If the core has four vertices, the lone attached leaf increases $R$ by at least $(1-1/(2\sqrt2))/2$: in the exact leaf formula, the $d-1$ other neighbors have degree at least 2, and $(d-1)(1/\sqrt{d-1}-1/\sqrt d)\le1/(2\sqrt d)$ with $d\le4$. Hence $R\ge4/\sqrt6+1/3+(1-1/(2\sqrt2))/2>\sqrt5$. With a triangular core, the two leaves either attach to different core vertices (weight $2/\sqrt3+1/3+2/\sqrt6>\sqrt5$), form a path from the core (weight $3/\sqrt6+1/2+1/\sqrt2>\sqrt5$), or both attach to the same vertex ($S_5^*$).
\item At $n=4$, the only cyclic graph outside the complete multipartite family is $S_4^*$: with no leaves its complement is a matching, while one leaf leaves a triangle. The $n=3$ triangle is also complete multipartite. A complete multipartite graph has at most one positive adjacency eigenvalue because its adjacency quadratic form is $-\sum_C(\sum_{v\in C}x_v)^2$ on the zero-sum subspace (the sum runs over parts), so these graphs are not in the interval under consideration.
\item For $S_n^*$ at $n=4,5$, the equitable symmetric three-cell matrix on the hub, the paired leaves and the other leaves is \[
\begin{pmatrix}0&\sqrt2&\sqrt{n-3}\\\sqrt2&1&0\\\sqrt{n-3}&0&0\end{pmatrix}
\]
The remaining eigenvalues are $0$ and $-1$ (zero occurs $n-4$ times). Its characteristic polynomial $p(x)=x^3-x^2-(n-1)x+(n-3)$ has $p(0)>0>p(1/2)$, the Perron root is at least 2 by the triangle, and the determinant is negative, so $t<1/2$. Also $R(S_n^*)-\sqrt{n-1}\ge1/2-(2-\sqrt2)/\sqrt3$, which is $>3/20$ (use $\sqrt2>7/5,\sqrt3>12/7$). Then $R^2-(n-1)>2\sqrt3(3/20)>1/2$. This closes both exceptions.

\end{itemize}
\section{Trees with second eigenvalue between zero and one}

An induced $2K_2$ would give $t\ge1$ by interlacing; therefore a tree in this interval has diameter at most 3, since the first five vertices of a diametral path would otherwise contain an induced $2K_2$. The star has $t=0$; the rest are double stars with $a,b\ge1$ leaves on their two central vertices and $a+b=n-2$. On the four cell-constant coordinates (zero eigenvalues on leaf-difference directions), adjacency is the symmetric path with edge weights $\sqrt a,1,\sqrt b$. Its two positive eigenvalues have squared values that are roots of $y^2-(a+b+1)y+ab$; the larger root is greater than 1. At $y=1$ the polynomial equals $ab-a-b\ge0$ when $a,b\ge2$, which would force $t\ge1$. Up to symmetry $a=1$; the Randi\'{c} index is

\[
R=\frac1{\sqrt2}+\frac{n-3+1/\sqrt2}{\sqrt{n-2}}.
\]

For $n\ge5$ this exceeds $\sqrt n$: the difference equals $1/\sqrt2-(1-1/\sqrt2)/\sqrt{n-2}-2/(\sqrt n+\sqrt{n-2})$, increasing in $n$ and already positive at 5. The remaining $P_4$ has $R=1/2+\sqrt2$, $t=(\sqrt5-1)/2$, and $R^2-3>t$. The interval $0<t<1$ is now closed, strictly.

\section{Equality at the unit endpoint}

If equality held at $t=1$, Section~\ref{sec:energy} would force $m=L^2=n$ and equality in Favaron--Mah\'{e}o--Sacl\'{e}. Necessity of equality in the Cauchy--Schwarz step of that inequality forces $d_ud_v$ constant on edges: if $S=\sum_{uv\in E}\sqrt{d_ud_v}$, the proof runs $m^2\le R S\le RmL$. Connectedness then forces regularity or bipartite biregularity by propagation along walk parity. In the regular case $m=n$ forces degree 2; in the biregular case with side-degrees $d,e$, $|U|=m/d,|V|=m/e$ gives $1/d+1/e=1$, hence $d=e=2$. In either case $L=2$ and $m=L^2=4$, making the graph $C_4$, which has $t=0$. Thus equality occurs only at the larger stars identified in Section~\ref{sec:energy}, proving Theorem~\ref{th:row}.

\section{The sharp coefficient}\label{sec:sharp}

Write $t=\lambda_2$ and $F=R^2-(n-1)$. If $t\le0$, the classical star lower bound already proves the claim with its stated equality. If $t\ge c_*$, Section~\ref{sec:energy} gives $F\ge t^2\ge c_*t$. In fact $t=c_*$ is impossible: adjacency eigenvalues are algebraic integers, whereas the norm of $c_*=(\sqrt2-3/4)(1+\sqrt5)/2$ in $\mathbb Q(\sqrt2,\sqrt5)$ is $529/256$, not integral. Hence this range is strict. For $0<t<c_*$ it suffices to exceed $7/6$, since $1<c_*<27/25$ and $c_*^2<7/6$.

\begin{itemize}
\item Cyclic, $n\ge7$. In Section~\ref{sec:cyclic} the 2-core of size at least four gives excess $R-\sqrt{n-1}>29/125$. A triangular core gives at least $1/2-(2-\sqrt2)/\sqrt{n-1}>1/4$ by Gao--Lu. Thus $F>2(29/125)(12/5)+(29/125)^2>7/6$.
\item Cyclic, $n=6$. A 2-core of size at least five has excess at least $f(4)>0.37$. For a four-vertex core, retain its first added leaf. The five-vertex graph considered in Section~\ref{sec:cyclic} has $R>2.28$, hence leaf transfer gives excess $>0.28$. With a triangular core, if an attachment reaches distance at least two or two different core vertices receive leaves, retain the corresponding five-vertex subgraph from Section~\ref{sec:cyclic} (pendant path of two edges or leaves at different vertices). Removing the remaining vertex is deletion of a leaf, and Section~\ref{sec:cyclic} again gives excess $>0.28$. This suffices for $F>7/6$. Otherwise the graph is $S_6^*$; its polynomial in Section~\ref{sec:cyclic} has $p(2/3)<0<p(0)$, so $t<2/3$, whereas $R(S_6^*)>2.47$ gives $F>1>c_*t$.
\item Small cyclic graphs. For $n=5$, all the cases in Section~\ref{sec:cyclic} except $S_5^*$ have $R>2.28$ (including the four-vertex core plus a leaf), so $F>7/6$. For $n\le4$ the only cyclic graph with positive $t$ is $S_4^*$. Both $S_4^*,S_5^*$ have $t<1/2$, $F>0.56$ by the exact expressions in Section~\ref{sec:cyclic} (already $R(S_4^*)>1.89$ and $R(S_5^*)>2.20$), while $c_*t<0.54$.
\item Nonstar trees. At $n\ge5$ they contain an induced tree of order five containing a $P_4$: add a neighboring vertex to a $P_4$. That five-vertex tree is $P_5$ or the double star with leaf counts $1,2$; both have $R>2.26$. Deleting leaves down to this subtree gives excess $>0.26$. Once $n\ge6$ this yields $F>7/6$. At $n=5$ the same two graphs have $t\le1$ (by the path spectrum and the double-star formula), and $R>2.26$ gives $F>1.08>c_*$. At $n=4$ the only nonstar tree is $P_4$, which attains the claimed optimum.

\end{itemize}
For optimality, the four-vertex path has \(R=1/2+\sqrt2\), \(\lambda_2=(\sqrt5-1)/2>0\), and \(R^2-3=\sqrt2-3/4\). The strict cases established above leave only \(P_4\) and the stars of order at least three as equality cases. This proves Theorem~\ref{th:sharp}.

\appendix
\section{Exact checks of the finite margins}
All terminating decimals in the proof denote rational numbers. The radical estimates follow by squaring positive endpoints. For example one can use
\[
\begin{gathered}
1.414213<\sqrt2<1.414214,\qquad 1.732050<\sqrt3<1.732051,\\
2.236067<\sqrt5<2.236068,\qquad 2.449489<\sqrt6<2.449490.
\end{gathered}
\]
For the elementary excess comparisons, \(f'(x)>0\) at \(x\ge3\) since \(x^2f'(x)=
(\sqrt2-1)x^{3/2}/2+\sqrt{2x}/2-1>0\). The pendant-edge estimate for a four-vertex core plus a leaf uses the identity
\[
(d-1)\bigl((d-1)^{-1/2}-d^{-1/2}\bigr)
=\frac{\sqrt{d-1}}{\sqrt d(\sqrt d+\sqrt{d-1})}
<\frac1{2\sqrt d}.
\]
For the end of the large positive-eigenvalue range, \(\mathbb Q(\sqrt2,\sqrt5)\) has independent sign flips, so the norm of \(c_*\) is the product of
\((( -3/4)^2-2)^2\) and \(((1-5)/4)^2\), namely \(529/256\).
For the path of order five, \(R(P_5)=1+\sqrt2\) and \(\lambda_2(P_5)=1\).
For the rational comparison in Section~\ref{sec:sharp},
\(c_*^2<(27/25)^2=729/625<7/6\); the last strict inequality is \(4374<4375\).
The proof does not require graph enumeration.

\noindent AI tools used: ChatGPT
\end{document}